\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{445990}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Extremes of a balanced walk},pdfauthor={Jaden Wong},pdfsubject={Joint visits to the two boundaries of the smallest strip}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\E}{\mathbb E}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Lattice paths}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Extremes of a balanced walk\par}
\vspace{.55em}
\noindent{\Large Joint visits to the two boundaries of the smallest strip\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A15}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
A balanced word of unit steps has a smallest containing strip after vertical translation. We count visits to both endpoints of this strip, treating the starting and finishing instants as one. A symmetric product over edge crossing counts gives the joint law conditional on the range. A second expression for the mixed moment uses two paths across the strip. We obtain the limiting expected proportion of visits to either boundary for fixed range and give conditional covariance tables for lengths 28 through 56 in steps of four.
\end{abstract}
\section{Choosing the origin}
Take a word with $n$ plus signs and $n$ minus signs. Read it as a walk starting from zero with increments $+1,-1$. Count the heights at times $0,\ldots,2n-1$, excluding the last height since it returns to zero. Write $h$ for maximum minus minimum and $A,B$ for the visit counts at the minimum and maximum. All three are unchanged by rotating the word because the cyclic heights undergo a common vertical translation. We count different linear words, so a change of origin may still give a different outcome.

For example $++--++--$ has heights $0,1,2,1,0,1,2,1$. It has $h=2$ and $A=B=2$. There are four distinct rotations even though there are eight possible cuts. A count that divides by a supposed common orbit length would miscount such examples.

Translate the minimum to zero. Let $k_i$ count up crossings from $i-1$ to $i$ for $1\le i\le h$. Exactly as many down crossings use that edge, since a closed path enters and leaves the upper part equally often. The $k_i$ are positive with sum $n$. Each visit to zero is followed by an up crossing and each visit to the maximum is preceded by one, so
\[
 A=k_1,\qquad B=k_h .
\]

\section{A product for the crossing counts}
\begin{thm}
The number of balanced words with prescribed positive crossing counts of sum $n$ is
\[
 \frac{2n}{k_1}\prod_{i=1}^{h-1}
 \binom{k_i+k_{i+1}-1}{k_{i+1}}.
\]
For $h\ge2$ an equivalent expression is
\[
 2n\left(\prod_{i=2}^{h-1}k_i\right)
 \prod_{i=1}^{h-1}\frac{(k_i+k_{i+1}-1)!}{k_i!\,k_{i+1}!}.
\]
\end{thm}
\begin{proof}
First count words starting at a minimum. Such a walk gives an ordered rooted tree by moving to a new child on each up step and back to the parent on each down step. Conversely traverse the children in order, returning along each edge after its descendants. This is the ordinary contour correspondence, also used in labelled versions such as \cite{plane}. The number of vertices at depth $i$ is $k_i$.

The root has $k_1$ children. At level $i$ distribute the next $k_{i+1}$ children among $k_i$ ordered parents by a weak composition. The list of child numbers at every level recovers the ordered tree because the children are read consecutively by parent. Multiplication gives the product of binomial coefficients.

Now mark one minimum time in a general word and cut there. Keep its former time index as part of the output. This bijects marked words with minimum-start words and an arbitrary index from zero to $2n-1$. Given the index, undo the rotation and put the mark back, even for a periodic word. There are $k_1$ possible marks on each original word. This proves the first formula. Factoring $k_i$ out of each binomial coefficient cancels the initial denominator and gives the second.
\end{proof}
The second form is invariant under reversal of the list. Exchanging plus and minus signs gives the same symmetry directly. In particular $A,B$ have the same marginal law at fixed range. For $h=1$ the first formula gives two alternating words. For $h=2$ it reduces to $2\binom n{A}$ for $1\le A<n$, and $B=n-A$. Thus the conditional distribution is a fair binomial conditioned to avoid its two endpoints.

\section{An independent strip calculation}
Let $M_h$ be the adjacency matrix of the path on vertices $0,\ldots,h$ and let $T_h=\operatorname{tr}(M_h^{2n})$, with $T_j=0$ for negative $j$. Denote by $W_h$ the number of linear words of range exactly $h$. A closed walk in this path gives a word and a starting height. A word of range $j\le h$ has $h-j+1$ possible translations into the strip. Hence
\[
 T_h=\sum_{j=1}^h(h-j+1)W_j,\qquad
 W_h=T_h-2T_{h-1}+T_{h-2}.
\]
The second difference removes all translations of smaller ranges. In particular the total over ranges up to $n$ must be $\binom{2n}{n}$.

\begin{prop}
For $1\le h\le n$, writing $\E_h$ for expectation conditional on range $h$, we have
\begin{align*}
 W_h\E_h A&=2n\big((M_h^{2n})_{00}-(M_{h-1}^{2n})_{00}\big),\\
 W_h\E_h(AB)&=2n\sum_{d=1}^{2n-1}
 (M_h^d)_{0h}(M_h^{2n-d})_{h0}.
\end{align*}
\end{prop}
\begin{proof}
Cut at a marked minimum and retain the original time. The resulting walk starts at zero and must reach $h$, which gives the difference in the first equation. For a second mark at a maximum let $d$ be the clockwise distance from the marked minimum. The initial segment goes from zero to $h$, and the remainder goes back to zero. Both stay in the strip and together necessarily use both extremes. The selected visit need not be the first maximum. Concatenation and the retained index undo the decomposition.
\end{proof}
The second expression vanishes termwise unless $h\le d\le 2n-h$ and $d$ has the parity of $h$. It gives a way to calculate covariance without listing the full joint distribution. Only the two one-sided moments and the mixed moment are required.

\section{A fixed strip over a long time}
For each fixed $h\ge1$ we have
\[
 \lim_{n\to\infty}\frac{\E_h A}{2n}
 =\frac{2}{h+2}\sin^2\frac{\pi}{h+2}.
\]
Indeed the eigenvectors of $M_h$ have coordinates
\[
 v_j(i)=\sqrt{\frac{2}{h+2}}\sin\frac{(i+1)j\pi}{h+2},
 \qquad 1\le j\le h+1.
\]
The sine addition formula gives the eigenvalues $2\cos(j\pi/(h+2))$, with the fictitious neighboring coordinates zero at both ends. The eigenvalues are distinct, and the normalization follows by summing $\sin^2$ using the geometric sum of roots of unity.

The two extreme eigenvalues have opposite signs and common magnitude $\rho=2\cos(\pi/(h+2))$. For even powers they give $T_h\sim 2\rho^{2n}$. The diagonal entry at zero has the same leading terms weighted by $v_1(0)^2=v_{h+1}(0)^2$. All narrower strips have strictly smaller spectral radius, so the two differences in the previous section preserve the respective leading terms. Dividing proves the claim. At height two the proportion is one quarter, consistent with the elementary binomial calculation.

\section{One extra crossing above the minimum}
The sign can be settled explicitly one unit below the largest possible range. Assume $h=n-1\ge2$. The positive list $k$ now has one entry equal to two, with all others one. For a doubled endpoint the product formula gives $2n$ words. For an interior double it gives $4n$. Indeed the symmetric product has every adjacent factorial ratio equal to one, and only an interior double contributes an extra factor.

There are two endpoint choices and $h-2$ interior choices, giving $4n(h-1)$ words. Each of $A$ and $B$ equals one plus the indicator that its own endpoint is doubled. The two indicators have disjoint support and common probability $1/(2(h-1))$. Consequently
\[
 \operatorname{Cov}_h(A,B)=-\frac{1}{4(h-1)^2},\qquad
 \Pr_h(A=B=1)=\frac{h-2}{h-1}.
\]
At $n=14$ and $h=13$ this gives 672 words and covariance $-1/576$, visible in the first table. At the maximum range all crossing counts are one, so both visit counts are deterministic. These two rows test the endpoint convention particularly well because counting the closing instant again would change the visit statistics.

\section{Computing the tables}
Fixing the first and last crossing counts $a,b$, let $F(n,h,a,b)$ denote the sum of the binomial products before multiplying by $2n/a$. At height one it is the indicator of $n=a=b$. At height two it is $\binom{n-1}b$ when $a+b=n$ and zero otherwise. For larger heights split at $k_2=i$ to obtain
\[
 F(n,h,a,b)=\sum_{i=1}^{n-a-b-h+3}
 \binom{a+i-1}{i} F(n-a,h-1,i,b).
\]
The upper limit leaves at least one crossing for each other intermediate edge. Empty ranges give zero. Storing the subproblems avoids generating all positive compositions for large $n$.

The tables report $\E_h A$, $P_1=\Pr_h(A=1)$, $P_{11}=\Pr_h(A=B=1)$ and the covariance of $A$ and $B$. For example at 28 steps and range five the joint probability is about $0.19046$, below the product of the two marginal probabilities. The numerical signs alone do not prove a covariance inequality for all ranges.

The Python program compares the full joint counts against direct enumeration through 18 steps, checks reflection and checks the total in every table. Lean 4.19.0 checked arithmetic for marking, endpoint bounds and second differences twice. The tree correspondence, spectral argument and numerical enumeration are outside Lean. OpenAI Codex generated the paper and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{28 steps}
The second column counts balanced words of range $h$. The remaining columns condition on that range. The two probability columns concern unique visits to the extremes.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$h$&words&mean&$P_1$&$P_{11}$&covariance\\\midrule
1&2&14.00000&0.00000&0.00000&0.00000\\
2&32764&7.00000&0.00085&0.00000&-3.49445\\
3&1355760&3.88736&0.08457&0.00025&-2.04020\\
4&6756120&2.48972&0.29396&0.04668&-0.69243\\
5&11246732&1.89332&0.47476&0.19046&-0.23230\\
6&10176488&1.61771&0.58897&0.32495&-0.09636\\
7&6289934&1.46093&0.66551&0.42798&-0.04996\\
8&2899260&1.35254&0.72567&0.51533&-0.02963\\
9&1022112&1.26849&0.77813&0.59665&-0.01861\\
10&274428&1.19916&0.82634&0.67595&-0.01181\\
11&54656&1.13986&0.87193&0.75512&-0.00726\\
12&7644&1.08791&0.91575&0.83516&-0.00407\\
13&672&1.04167&0.95833&0.91667&-0.00174\\
14&28&1.00000&1.00000&1.00000&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Most frequent range.} At $h=5$ there are 11246732 words out of 40116600. Very small probabilities and covariances can round to zero.
\clearpage\subsection*{32 steps}
The second column counts balanced words of range $h$. The remaining columns condition on that range. The two probability columns concern unique visits to the extremes.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$h$&words&mean&$P_1$&$P_{11}$&covariance\\\midrule
1&2&16.00000&0.00000&0.00000&0.00000\\
2&131068&8.00000&0.00024&0.00000&-3.99817\\
3&9479552&4.43397&0.05530&0.00005&-2.50392\\
4&66741128&2.79441&0.23870&0.02553&-0.92892\\
5&142840384&2.07141&0.42055&0.14179&-0.32033\\
6&157490928&1.73904&0.54167&0.26995&-0.13069\\
7&116689920&1.55909&0.62041&0.36926&-0.06600\\
8&65245840&1.44092&0.67896&0.44931&-0.03920\\
9&28768000&1.35200&0.72813&0.52084&-0.02542\\
10&10126336&1.27978&0.77236&0.58889&-0.01715\\
11&2833152&1.21849&0.81364&0.65576&-0.01168\\
12&619008&1.16501&0.85298&0.72260&-0.00784\\
13&102144&1.11748&0.89098&0.79010&-0.00503\\
14&12000&1.07467&0.92800&0.85867&-0.00291\\
15&896&1.03571&0.96429&0.92857&-0.00128\\
16&32&1.00000&1.00000&1.00000&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Most frequent range.} At $h=6$ there are 157490928 words out of 601080390. Very small probabilities and covariances can round to zero.
\clearpage\subsection*{36 steps}
The second column counts balanced words of range $h$. The remaining columns condition on that range. The two probability columns concern unique visits to the extremes.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$h$&words&mean&$P_1$&$P_{11}$&covariance\\\midrule
1&2&18.00000&0.00000&0.00000&0.00000\\
2&524284&9.00000&0.00007&0.00000&-4.49942\\
3&65721990&4.98266&0.03590&0.00001&-2.95189\\
4&641824140&3.10417&0.19402&0.01378&-1.18516\\
5&1735657782&2.25145&0.37332&0.10541&-0.42128\\
6&2286308064&1.85706&0.50062&0.22594&-0.17066\\
7&1972678320&1.65010&0.58298&0.32343&-0.08389\\
8&1283048460&1.52048&0.64152&0.39958&-0.04904\\
9&667814418&1.42625&0.68875&0.46485&-0.03201\\
10&284655888&1.35115&0.73021&0.52527&-0.02216\\
11&99956736&1.28805&0.76832&0.58361&-0.01577\\
12&28792764&1.23330&0.80430&0.64124&-0.01132\\
13&6717312&1.18476&0.83883&0.69894&-0.00807\\
14&1241100&1.14109&0.87231&0.75716&-0.00561\\
15&175104&1.10136&0.90502&0.81620&-0.00369\\
16&17748&1.06491&0.93712&0.87627&-0.00218\\
17&1152&1.03125&0.96875&0.93750&-0.00098\\
18&36&1.00000&1.00000&1.00000&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Most frequent range.} At $h=6$ there are 2286308064 words out of 9075135300. Very small probabilities and covariances can round to zero.
\clearpage\subsection*{40 steps}
The second column counts balanced words of range $h$. The remaining columns condition on that range. The two probability columns concern unique visits to the extremes.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$h$&words&mean&$P_1$&$P_{11}$&covariance\\\midrule
1&2&20.00000&0.00000&0.00000&0.00000\\
2&2097148&10.00000&0.00002&0.00000&-4.99982\\
3&453457952&5.53275&0.02312&0.00000&-3.38216\\
4&6060361448&3.41818&0.15772&0.00735&-1.45562\\
5&20443446250&2.43409&0.33175&0.07814&-0.53414\\
6&31759426300&1.97379&0.46399&0.18976&-0.21629\\
7&31349061760&1.73643&0.55061&0.28592&-0.10403\\
8&23119448580&1.59346&0.61032&0.36019&-0.05944\\
9&13721674160&1.49321&0.65663&0.42154&-0.03854\\
10&6767612300&1.41506&0.69619&0.47667&-0.02692\\
11&2808963040&1.35021&0.73196&0.52890&-0.01957\\
12&983721960&1.29431&0.76537&0.57984&-0.01453\\
13&289523520&1.24495&0.79720&0.63038&-0.01086\\
14&70918640&1.20061&0.82791&0.68104&-0.00809\\
15&14227200&1.16031&0.85780&0.73214&-0.00593\\
16&2280720&1.12333&0.88705&0.78389&-0.00421\\
17&281280&1.08916&0.91581&0.83646&-0.00283\\
18&25080&1.05742&0.94418&0.88995&-0.00170\\
19&1440&1.02778&0.97222&0.94444&-0.00077\\
20&40&1.00000&1.00000&1.00000&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Most frequent range.} At $h=6$ there are 31759426300 words out of 137846528820. Very small probabilities and covariances can round to zero.
\clearpage\subsection*{44 steps}
The second column counts balanced words of range $h$. The remaining columns condition on that range. The two probability columns concern unique visits to the extremes.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$h$&words&mean&$P_1$&$P_{11}$&covariance\\\midrule
1&2&22.00000&0.00000&0.00000&0.00000\\
2&8388604&11.00000&0.00001&0.00000&-5.49994\\
3&3120018000&6.08377&0.01479&0.00000&-3.79580\\
4&56496917400&3.73567&0.12814&0.00388&-1.73541\\
5&235363154576&2.61952&0.29496&0.05771&-0.65786\\
6&427272470240&2.09040&0.43075&0.15958&-0.26740\\
7&476914052912&1.81978&0.52177&0.25418&-0.12663\\
8&392255713872&1.66157&0.58345&0.32771&-0.07068\\
9&259580037860&1.55440&0.62966&0.38673&-0.04517\\
10&143912912000&1.47291&0.66800&0.43819&-0.03152\\
11&68057328790&1.40625&0.70203&0.48595&-0.02315\\
12&27648289812&1.34927&0.73345&0.53190&-0.01749\\
13&9656783136&1.29919&0.76315&0.57706&-0.01342\\
14&2889169140&1.25432&0.79165&0.62200&-0.01036\\
15&734761984&1.21358&0.81927&0.66708&-0.00798\\
16&156928156&1.17622&0.84622&0.71255&-0.00608\\
17&27653472&1.14169&0.87266&0.75856&-0.00455\\
18&3918332&1.10960&0.89869&0.80524&-0.00329\\
19&429440&1.07961&0.92439&0.85266&-0.00224\\
20&34188&1.05148&0.94981&0.90090&-0.00136\\
21&1760&1.02500&0.97500&0.95000&-0.00063\\
22&44&1.00000&1.00000&1.00000&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Most frequent range.} At $h=7$ there are 476914052912 words out of 2104098963720. Very small probabilities and covariances can round to zero.
\clearpage\subsection*{48 steps}
The second column counts balanced words of range $h$. The remaining columns condition on that range. The two probability columns concern unique visits to the extremes.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$h$&words&mean&$P_1$&$P_{11}$&covariance\\\midrule
1&2&24.00000&0.00000&0.00000&0.00000\\
2&33554428&12.00000&0.00000&0.00000&-5.99998\\
3&21432805382&6.63542&0.00939&0.00000&-4.19523\\
4&521892798908&4.05604&0.10399&0.00203&-2.02042\\
5&2663501887216&2.80771&0.26231&0.04245&-0.79134\\
6&5610891791580&2.20760&0.40027&0.13423&-0.32375\\
7&7025132958720&1.90138&0.49552&0.22675&-0.15176\\
8&6372231927856&1.72613&0.55968&0.30008&-0.08294\\
9&4630491111936&1.61105&0.60642&0.35786&-0.05205\\
10&2829618165000&1.52580&0.64410&0.40682&-0.03606\\
11&1487807064384&1.45721&0.67687&0.45128&-0.02655\\
12&680234453208&1.39914&0.70674&0.49343&-0.02026\\
13&271508318592&1.34838&0.73473&0.53443&-0.01579\\
14&94588814496&1.30306&0.76143&0.57494&-0.01245\\
15&28666252032&1.26199&0.78720&0.61535&-0.00986\\
16&7510165344&1.22435&0.81227&0.65593&-0.00780\\
17&1684907136&1.18958&0.83679&0.69684&-0.00613\\
18&319422528&1.15724&0.86089&0.73822&-0.00475\\
19&50227584&1.12702&0.88465&0.78015&-0.00360\\
20&6379968&1.09865&0.90812&0.82270&-0.00264\\
21&629376&1.07192&0.93136&0.86592&-0.00182\\
22&45264&1.04666&0.95440&0.90986&-0.00112\\
23&2112&1.02273&0.97727&0.95455&-0.00052\\
24&48&1.00000&1.00000&1.00000&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Most frequent range.} At $h=7$ there are 7025132958720 words out of 32247603683100. Very small probabilities and covariances can round to zero.
\clearpage\subsection*{52 steps}
The second column counts balanced words of range $h$. The remaining columns condition on that range. The two probability columns concern unique visits to the extremes.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$h$&words&mean&$P_1$&$P_{11}$&covariance\\\midrule
1&2&26.00000&0.00000&0.00000&0.00000\\
2&134217724&13.00000&0.00000&0.00000&-6.50000\\
3&147094169040&7.18748&0.00593&0.00000&-4.58327\\
4&4789140665400&4.37877&0.08428&0.00105&-2.30734\\
5&29744678225626&2.99852&0.23327&0.03109&-0.93349\\
6&72307568197228&2.32578&0.37216&0.11284&-0.38510\\
7&100959295398208&1.98203&0.47127&0.20269&-0.17939\\
8&100200783167316&1.78814&0.53820&0.27600&-0.09636\\
9&79095938589850&1.66414&0.58596&0.33325&-0.05933\\
10&52538695724944&1.57463&0.62343&0.38059&-0.04063\\
11&30190364840168&1.50391&0.65533&0.42261&-0.02984\\
12&15213110595332&1.44470&0.68399&0.46183&-0.02286\\
13&6765217630106&1.39328&0.71061&0.49958&-0.01798\\
14&2660640437000&1.34755&0.73583&0.53659&-0.01437\\
15&924718878720&1.30621&0.76007&0.57329&-0.01159\\
16&283155021240&1.26837&0.78356&0.60997&-0.00938\\
17&75989630080&1.23343&0.80649&0.64683&-0.00758\\
18&17738087640&1.20094&0.82898&0.68399&-0.00610\\
19&3564288000&1.17056&0.85111&0.72155&-0.00487\\
20&607940060&1.14204&0.87294&0.75958&-0.00382\\
21&86349120&1.11514&0.89454&0.79814&-0.00293\\
22&9942348&1.08971&0.91593&0.83726&-0.00216\\
23&891904&1.06559&0.93715&0.87698&-0.00150\\
24&58500&1.04267&0.95822&0.91733&-0.00093\\
25&2496&1.02083&0.97917&0.95833&-0.00043\\
26&52&1.00000&1.00000&1.00000&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Most frequent range.} At $h=7$ there are 100959295398208 words out of 495918532948104. Very small probabilities and covariances can round to zero.
\clearpage\subsection*{56 steps}
The second column counts balanced words of range $h$. The remaining columns condition on that range. The two probability columns concern unique visits to the extremes.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$h$&words&mean&$P_1$&$P_{11}$&covariance\\\midrule
1&2&28.00000&0.00000&0.00000&0.00000\\
2&536870908&14.00000&0.00000&0.00000&-7.00000\\
3&1008964575392&7.73980&0.00372&0.00000&-4.96256\\
4&43734045146408&4.70343&0.06818&0.00054&-2.59361\\
5&328738022151644&3.19176&0.20742&0.02268&-1.08321\\
6&917965179165272&2.44515&0.34613&0.09476&-0.45123\\
7&1422941278230542&2.06229&0.44863&0.18139&-0.20947\\
8&1536442221191724&1.84836&0.51845&0.25463&-0.11098\\
9&1307218604694240&1.71444&0.56760&0.31182&-0.06709\\
10&934270145090436&1.62012&0.60524&0.35818&-0.04531\\
11&579381237667232&1.54703&0.63659&0.39843&-0.03306\\
12&316938373958388&1.48658&0.66434&0.43538&-0.02535\\
13&154216879003824&1.43449&0.68984&0.47054&-0.02004\\
14&67005996876028&1.38838&0.71385&0.50473&-0.01615\\
15&26023525624320&1.34679&0.73680&0.53844&-0.01318\\
16&9024769047840&1.30880&0.75897&0.57198&-0.01082\\
17&2786854412160&1.27375&0.78055&0.60554&-0.00892\\
18&762900017880&1.24117&0.80166&0.63928&-0.00735\\
19&183987804000&1.21071&0.82241&0.67330&-0.00603\\
20&38767312584&1.18209&0.84285&0.70766&-0.00491\\
21&7059019968&1.15509&0.86305&0.74244&-0.00396\\
22&1094818032&1.12955&0.88303&0.77766&-0.00314\\
23&141837696&1.10532&0.90284&0.81337&-0.00243\\
24&14938000&1.08226&0.92250&0.84959&-0.00181\\
25&1228864&1.06029&0.94203&0.88635&-0.00127\\
26&74088&1.03930&0.96145&0.92366&-0.00079\\
27&2912&1.01923&0.98077&0.96154&-0.00037\\
28&56&1.00000&1.00000&1.00000&0.00000\\
\bottomrule\end{tabular}\end{center}
\lead{Most frequent range.} At $h=8$ there are 1536442221191724 words out of 7648690600760440. Very small probabilities and covariances can round to zero.

\end{document}